\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath}
\usepackage{graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{innerconj}{Conjecture}
\newenvironment{conjecture}[1]{\renewcommand{\theinnerconj}{#1}\innerconj}{\endinnerconj}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\tb}{\bar\tau}
\hypersetup{pdftitle={All tau\_k-maximal graphs have the same size},pdfauthor={Deep Bhattacharjee}}
\providecommand{\doi}[1]{\url{https://doi.org/#1}}

\begin{document}

\title[All \texorpdfstring{$\tau_{\lowercase{k}}$}{tau\_k}-maximal graphs have the same size]{All \texorpdfstring{$\tau_{\lowercase{k}}$}{tau\_k}-maximal graphs have the same size}

\author{Deep Bhattacharjee}
\address{Formerly, Electro-Gravitational Space Propulsion Laboratory (EGSPL),\newline Bhubaneswar, Odisha 751030, India}
\email{d.bhattacharjee@erl-forschung.de}
\email{itsdeep@live.com}
\urladdr{https://orcid.org/0000-0003-0466-750X}
\thanks{Corresponding author: \href{mailto:d.bhattacharjee@erl-forschung.de}{d.bhattacharjee@erl-forschung.de}; ORCID \href{https://orcid.org/0000-0003-0466-750X}{\mbox{0000-0003-0466-750X}}}


\begin{abstract}
A graph is $\tau_k$-maximal if none of its subgraphs has $k+1$ edge-disjoint spanning trees, but adding any missing edge creates such a subgraph. Wang and Tian conjectured that every $\tau_k$-maximal graph on $n\ge 2k+2$ vertices has exactly $(k+1)(n-1)-1$ edges. We prove this conjecture.
\end{abstract}

\maketitle

\section{Introduction}

All graphs in this note are finite and simple. For a graph $H$ with at least two vertices, $\tau(H)$ denotes the largest number of edge-disjoint spanning trees of $H$, and for a graph $G$ we put
\[
\tb(G)=\max\{\tau(H): H\subseteq G,\ |V(H)|\ge 2\}.
\]
Adding an edge raises $\tb$ by at most one. Following Wang and Tian~\cite{WT}, a graph $G$ is \emph{$\tau_k$-maximal} if $\tb(G)\le k$ while $\tb(G+e)\ge k+1$ for every edge $e$ of the complement of $G$. Since $\tau(K_n)=\lfloor n/2\rfloor$, the complete graph $K_n$ is the only $\tau_k$-maximal graph on $n\le 2k+1$ vertices, so the interesting range is $n\ge 2k+2$. There Wang and Tian proved that a $\tau_k$-maximal graph has at most $(k+1)(n-1)-1$ edges, built a family of $\tau_k$-maximal graphs with exactly that many edges, and proved that every $\tau_1$-maximal graph on $n$ vertices has $2n-3$ edges. They proposed the following statement~\cite[Conjecture~1]{WT}.

\begin{conjecture}{1}\label{conj}
Let $k\ge1$ and $n\ge 2k+2$. Every $\tau_k$-maximal graph of order $n$ has exactly $(k+1)(n-1)-1$ edges.
\end{conjecture}

We prove it, together with a description of the $\tau_k$-maximal graphs by counting alone. For $X\subseteq V(G)$ let $e_G(X)$ be the number of edges of $G$ with both ends in $X$.

\begin{theorem}\label{thm:main}
Let $k\ge1$ and $n\ge2k+2$, and let $G$ be a graph with $n$ vertices. The following are equivalent.
\begin{enumerate}
\item[(a)] $G$ is $\tau_k$-maximal.
\item[(b)] $|E(G)|=(k+1)(n-1)-1$, and $e_G(X)\le (k+1)(|X|-1)-1$ for every $X\subseteq V(G)$ with $|X|\ge2$.
\end{enumerate}
In particular, Conjecture~\ref{conj} is true.
\end{theorem}

The proof has three steps. Section~\ref{sec:sparse} turns the condition $\tb(G)\le k$ into a counting condition, using the theorem of Nash-Williams and Tutte. Section~\ref{sec:tight} shows, by an exchange argument with tight sets, that all maximal edge sets satisfying the counting condition have the same size; in the language of matroids they are the bases of a count matroid. Section~\ref{sec:rank} computes the common size with one explicit example.

\section{The counting condition}\label{sec:sparse}

Throughout, $a=k+1\ge 2$. Call a graph $G$ \emph{$a$-sparse} if
\begin{equation}\label{eq:sparse}
e_G(X)\le a(|X|-1)-1\qquad\text{for every }X\subseteq V(G)\text{ with }|X|\ge2 .
\end{equation}
We use the theorem of Nash-Williams~\cite{NW} and Tutte~\cite{Tutte}: a graph $H$ has $a$ edge-disjoint spanning trees if and only if, for every partition $\mathcal P$ of $V(H)$ into $t$ parts, at least $a(t-1)$ edges of $H$ join different parts.

\begin{lemma}\label{lem:sparse}
For every graph $G$, $\tb(G)\le k$ if and only if $G$ is $(k+1)$-sparse.
\end{lemma}

\begin{proof}
If a subgraph $H$ of $G$ on a vertex set $X$ with $|X|\ge2$ has $a$ edge-disjoint spanning trees, then $e_G(X)\ge|E(H)|\ge a(|X|-1)$, and \eqref{eq:sparse} fails for $X$.

Conversely, suppose \eqref{eq:sparse} fails, and choose a set $X$ with $|X|\ge2$ and $e_G(X)\ge a(|X|-1)$ with $|X|$ as small as possible. Let $\mathcal P=\{P_1,\dots,P_t\}$ be a partition of $X$ with $t\ge2$. A part with at least two vertices is a smaller set than $X$, so by the choice of $X$ it spans at most $a(|P_i|-1)-1<a(|P_i|-1)$ edges; a part with one vertex spans $0=a(|P_i|-1)$ edges. Hence the number of edges of $G[X]$ joining different parts is at least
\[
e_G(X)-\sum_{i=1}^t a(|P_i|-1)\ \ge\ a(|X|-1)-a(|X|-t)=a(t-1).
\]
By the theorem of Nash-Williams and Tutte, $G[X]$ has $a$ edge-disjoint spanning trees, so $\tb(G)\ge a=k+1$.
\end{proof}

By Lemma~\ref{lem:sparse}, a graph $G$ on the vertex set $V$ of $K_n$ is $\tau_k$-maximal exactly when $E(G)$ is $(k+1)$-sparse and $E(G)\cup\{e\}$ is not, for every edge $e$ of $K_n$ outside $E(G)$. In other words, $E(G)$ is a maximal sparse subset of $E(K_n)$; here and below we call a set $F$ of edges sparse when the graph $(V,F)$ is $a$-sparse.

\section{Tight sets}\label{sec:tight}

Fix a sparse set $I$ of edges of $K_n$, and write $e(X)=e_I(X)$. A set $X\subseteq V$ with $|X|\ge2$ is \emph{tight} if $e(X)=a(|X|-1)-1$, that is, if \eqref{eq:sparse} holds for $X$ with equality.

\begin{lemma}\label{lem:tight}
\begin{enumerate}
\item[(i)] $e(X\cup Y)+e(X\cap Y)\ge e(X)+e(Y)$ for all $X,Y\subseteq V$.
\item[(ii)] If $X$ and $Y$ are tight and $|X\cap Y|\ge2$, then $X\cup Y$ is tight.
\item[(iii)] If $uv$ is an edge of $K_n$ outside $I$ and $I\cup\{uv\}$ is not sparse, then some tight set contains both $u$ and $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) An edge counted in $e(X)$ or in $e(Y)$ lies inside $X\cup Y$, and an edge counted in both lies inside $X\cap Y$.

(ii) Since $|X\cap Y|\ge2$, the set $X\cap Y$ satisfies \eqref{eq:sparse}, and by (i)
\[
e(X\cup Y)\ \ge\ \bigl(a(|X|-1)-1\bigr)+\bigl(a(|Y|-1)-1\bigr)-\bigl(a(|X\cap Y|-1)-1\bigr)=a(|X\cup Y|-1)-1 .
\]
The reverse inequality is \eqref{eq:sparse} for $X\cup Y$.

(iii) Some $X$ with $|X|\ge2$ has more than $a(|X|-1)-1$ edges of $I\cup\{uv\}$ inside it, and at most $a(|X|-1)-1$ edges of $I$. So $uv$ lies inside $X$, and $X$ is tight.
\end{proof}

\begin{lemma}\label{lem:exchange}
Let $I$ be a maximal sparse subset of $E(K_n)$ and let $J$ be any sparse subset. Then $|J|\le|I|$.
\end{lemma}

\begin{proof}
Tight sets refer to $I$. Let $M_1,\dots,M_p$ be the tight sets that are maximal under inclusion; every tight set lies inside one of them. If $|M_i\cap M_j|\ge2$, then $M_i\cup M_j$ is tight and contains both, so $M_i=M_i\cup M_j=M_j$. Hence two different sets $M_i$ share at most one vertex, and every edge of $K_n$ lies inside at most one of them. Moreover, if $uv\notin I$, then $I\cup\{uv\}$ is not sparse because $I$ is maximal, so by Lemma~\ref{lem:tight}(iii) the pair $uv$ lies inside some $M_i$.

Let $R$ be the set of edges of $K_n$ lying inside no $M_i$; by what we just proved, $R\subseteq I$. Counting the edges of $J$ according to the set $M_i$ they lie in,
\[
|J|=\sum_{i=1}^p e_J(M_i)+|J\cap R|\ \le\ \sum_{i=1}^p\bigl(a(|M_i|-1)-1\bigr)+|R|=\sum_{i=1}^p e_I(M_i)+|I\cap R|=|I| .
\]
Here $e_J(M_i)\le a(|M_i|-1)-1$ because $J$ is sparse, and $a(|M_i|-1)-1=e_I(M_i)$ because $M_i$ is tight.
\end{proof}

Applying Lemma~\ref{lem:exchange} in both directions gives the following.

\begin{corollary}\label{cor:same}
All maximal sparse subsets of $E(K_n)$ have the same size $r$, the largest size of a sparse subset. A graph on $n$ vertices is $\tau_k$-maximal if and only if it is $(k+1)$-sparse and has exactly $r$ edges.
\end{corollary}

\begin{remark}
In the language of matroids, Lemma~\ref{lem:exchange} says that the sparse sets are the independent sets of a matroid on $E(K_n)$. This is a special case of a theorem of Edmonds~\cite{Edmonds} on matroids defined by submodular functions, and such count matroids are well known in rigidity theory~\cite{LS,Whiteley}. The direct argument above keeps the note self-contained.
\end{remark}

\section{The rank}\label{sec:rank}

Taking $X=V$ in \eqref{eq:sparse} shows $r\le a(n-1)-1$. For the reverse inequality we need one sparse graph with $a(n-1)-1$ edges; Wang and Tian give a family of them~\cite{WT}, and the following one is quick to check.

\begin{lemma}\label{lem:example}
Let $n\ge 2a$. Split the vertex set into $A$ with $|A|=a$ and $B$ with $|B|=n-a\ge a$, fix $W\subseteq B$ with $|W|=a$, and fix two vertices $w,w'$ of $W$. Let $G_0$ have as edges all pairs inside $A$, all pairs between $A$ and $B$, and all pairs inside $W$ except $ww'$ (Figure~\ref{fig:g0}). Then $G_0$ is $a$-sparse and has $a(n-1)-1$ edges.
\end{lemma}

\begin{figure}[ht]
\centering
\includegraphics[width=0.62\textwidth]{figures/g0.png}
\caption{The graph $G_0$ for $a=3$ and $n=8$. On $A\cup W$ it is the complete graph $K_6$ without the edge $ww'$, and each vertex of $B\setminus W$ is joined to the three vertices of $A$. It has $20=3\cdot7-1$ edges.}
\label{fig:g0}
\end{figure}

\begin{proof}
The number of edges is $\binom a2+a(n-a)+\binom a2-1=a(n-1)-1$.

Put $C=A\cup W$. On $C$ the graph $G_0$ is the complete graph on $2a$ vertices without the edge $ww'$, and each vertex outside $C$ is adjacent exactly to the vertices of $A$. We first check \eqref{eq:sparse} for sets $Y\subseteq C$ with $y=|Y|\ge2$. If $y=2a$, then $Y=C$ and $e_{G_0}(Y)=\binom{2a}2-1=a(2a-1)-1$, which is \eqref{eq:sparse} with equality. If $y\le 2a-1$, then $(y-1)(2a-y)\ge2$: for $y=2$ the product is $2a-2\ge2$, and for $y\ge3$ the first factor is at least $2$ and the second at least $1$. This rearranges to $y(y-1)\le 2a(y-1)-2$, so
\[
e_{G_0}(Y)\le\binom y2\le a(y-1)-1 .
\]

Now let $X\subseteq V$ with $|X|\ge2$, and put $Y=X\cap C$ and $Z=X\setminus C$. There are no edges inside $Z$, and a vertex of $Z$ has at most $|X\cap A|\le\min(a,|Y|)$ neighbours in $X$. Hence
\[
e_{G_0}(X)\le e_{G_0}(Y)+|Z|\min(a,|Y|).
\]
If $|Y|\ge2$, this is at most $a(|Y|-1)-1+a|Z|=a(|X|-1)-1$. If $|Y|=1$, it is at most $|Z|\le a|Z|-1=a(|X|-1)-1$, as $|Z|\ge1$ and $a\ge2$. If $Y=\emptyset$, it is $0\le a(|X|-1)-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:example} and the upper bound above, $r=a(n-1)-1=(k+1)(n-1)-1$ when $n\ge 2k+2$. Corollary~\ref{cor:same} now says that $G$ is $\tau_k$-maximal exactly when it is $(k+1)$-sparse and has $(k+1)(n-1)-1$ edges, which is condition~(b).
\end{proof}

\begin{remark}
Lemma~\ref{lem:sparse} holds for every $n$, and for $n\le 2k+1$ the whole edge set of $K_n$ is $(k+1)$-sparse, since a set $X$ with $2\le|X|\le 2k+1$ spans $\binom{|X|}2\le(k+1)(|X|-1)-1$ edges. So in that range the rank is $\binom n2$ and $K_n$ is the only $\tau_k$-maximal graph, in line with the observation of Wang and Tian. The proof above also gives back their upper bound and their result for $k=1$.
\end{remark}

\begin{remark}
For $k=1$, condition (b) says $|E(G)|=2n-3$ and $e_G(X)\le 2|X|-3$ whenever $|X|\ge2$. These are the Laman graphs, the generically minimally rigid graphs in the plane~\cite{Laman}. So the $\tau_1$-maximal graphs are exactly the Laman graphs, and in general the $\tau_k$-maximal graphs are the bases of the $(k+1,k+2)$ count matroid.
\end{remark}

\begin{remark}
Theorem~\ref{thm:main} also says that a $\tau_k$-maximal graph can be grown greedily: starting from any $(k+1)$-sparse graph on $n\ge 2k+2$ vertices and adding edges one at a time as long as the graph stays sparse always ends with $(k+1)(n-1)-1$ edges. Whether a given set of edges is sparse can be decided in polynomial time, for instance with the pebble game of Lee and Streinu~\cite{LS}.
\end{remark}

\section*{Declarations}

\subsection*{Funding} No funding was received for conducting this study.

\subsection*{Competing interests} The author has no competing interests to declare that are relevant to the content of this article.

\subsection*{Data availability} No data were used for the research described in this article.

\subsection*{Use of generative AI} During the preparation of this work the author used Claude (Anthropic) to search the literature, to find and check the proofs, and to draft the text. The author checked every step of the proofs and every reference, and takes full responsibility for the content.

\end{document}